\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{refblue}{RGB}{19,68,112}
\usepackage[colorlinks=true,allcolors=refblue]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}
\newtheorem*{finitetheorem}{Finite-length theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\C}{\mathbb C}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}

\newcommand{\KL}{\mathcal D}
\newcommand{\del}{\delta}
\newcommand{\tn}{t_\lambda}
\newcommand{\rcrit}{r_\lambda}
\newcommand{\xc}{u_\lambda}
\newcommand{\dc}{0.30157254215770082444752}
\newcommand{\bmax}{b_*}

\newcommand{\pin}[1]{\texttt{#1}}
\hypersetup{pdftitle={A Lean proof of two distance bounds for exact qubit codes},
  pdfauthor={Javier Capello},pdfsubject={Quantum error detection. AI-developed mathematics. Preprint.}}
\title{\vspace{-2.1em}A Lean proof of two distance bounds\\for exact qubit codes}
\author{Javier Capello\\\small Project lead and corresponding editor}
\date{\small 27 December 2026 \enspace$\cdot$\enspace Preprint \enspace$\cdot$\enspace Not peer reviewed\\[.5em]
AI agents developed the mathematics, wrote the programs and Lean proofs,\\
and drafted this manuscript under the author's direction.}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We prove two upper bounds on the distance $d$ of an exact code of
$N$ qubits with complex dimension at least two. First, $d/N<0.3168$
for every $N\ge409\,600\,000$. A finite Fourier argument gives this
strict improvement on the asymptotic bound of Rains without using the
shadow inequality. Second, along any sequence with $N\to\infty$,
the limit superior of $d/N$ is at most $\dc$.
This rational number lies inside the interval reported by Ruiyang Chen
for the limiting value of the real shadow linear program at subexponential
dimension. Our proof constructs dual tests by deforming a coefficient
identity and combining finitely many concentration windows. Lean verifies
both bounds from the Pauli detection condition, including the arithmetic
of the contour estimates. The results allow degeneracy, nonadditivity
and a single encoded qubit.
\end{abstract}

\section{The distance bounds}\label{sec:intro}

How large can the relative distance of a quantum code be if it need
only encode one qubit? Let $V:\C^L\to(\C^2)^{\otimes N}$ be an isometry
with $L\ge2$. The code detects $W$ if $V^*WV$ is scalar.
Its distance is the least number of nonidentity factors in a Pauli
product it fails to detect. Such a product exists since the Pauli
products span the full matrix algebra. With $P=VV^*$, detection is
equivalent to $PWP$ being a scalar multiple of $P$.
Throughout, $N,L,d$ are natural numbers, $N>0$, and $d$ may be
any guaranteed distance, so all Pauli products of weight less than
$d$ are detected.

\phantomsection\label{th:finite}
\begin{finitetheorem}
For every such code,
\[
 N\ge409\,600\,000\qquad\Longrightarrow\qquad
 \frac dN<\beta:=0.3168 .
\]
\end{finitetheorem}

This alone rules out equality in the bound $\bmax=(3-\sqrt3)/4$
of Rains \cite[Theorem~5.6, (5.45)]{asymptotic}, since
$(3-4\beta)^2>3$ and $3-4\beta>0$. The question in \cite{zoo}
allows $L=2$ at every length. An upper bound of zero on the
asymptotic rate still permits this case. See, for example, the rate
bound of Zhang and Chen \cite[Supplement, Eq.~(62) and the paragraph following it]{zc}.

\begin{theorem}[Asymptotic bound]\label{th:main}
If $N_j\to\infty$ and $V_j$ are codes as above with dimensions
$L_j\ge2$ and guaranteed distances $d_j$, then
\[
 \limsup_{j\to\infty}\frac{d_j}{N_j}\le
 \del:=\frac{30157254215770082444752}{10^{23}}=\dc .
\]
\end{theorem}

For every $\gamma>\del$, the proof gives $d/N<\gamma$ at all
sufficiently large lengths, uniformly in $L$. We give no explicit
length threshold for this sharper conclusion. All finite decimals in
definitions and inequalities denote rationals.

\paragraph{Related results.}
Chen \cite[Theorems~1.1 and~1.2]{chen} gives an upper bound for
the same code class and reports a matching lower bound for the real
shadow linear program when $\log L=o(N)$. He expresses his constant
$\delta_{\rm C}$ as a boundary derivative. His Appendix~A places it in
\[
 0.30157254215769 < \delta_{\rm C} < 0.30157254215771 .
\]
Our rational $\del$ is inside this interval. We claim neither a strict
improvement on $\delta_{\rm C}$ nor equality with it. Chen's
\href{https://github.com/Crykkkk/math/blob/7b34b56ed27e7d1f4df9b9f696eb9d47e3d701e8/lean/README.md}{Lean companion}
specifies the analytic steps left to the manuscript. Here the
formal proof includes the analytic estimates and the passage to the
limit. It supplies an upper bound only.

Other approaches also exclude the Rains endpoint. Gu reports the
bounds $\limsup d/N<0.316985$ \cite{gu} and
$d\le0.3163567009N+O(1)$ \cite{gu2}. Yu and Qian \cite{yu}
report $\limsup d/N<0.316099683371$. The point of our simpler
result is the explicit cutoff and its short proof. Neither of our
results supplies a matching family of codes.

\paragraph{Two routes through the proof.}
For the finite-length theorem, read Section~\ref{sec:codes} and then
Section~\ref{sec:far} through \eqref{eq:marginfar}. A single nonnegative
Fourier test suffices. For Theorem~\ref{th:main}, the shadow inequality
allows a second test. A coefficient identity gives a simple bound with
leading term $N/3$. Its undeformed coefficients, after multiplication by
layer sizes, concentrate near $\bmax N$. We insert a length-dependent
exponential into that identity. This preserves its exact cancellation
and moves the concentration point down to $\del N$. A test built at
just one point has no useful sign in its remote tail. We combine a
finite collection of such tests with the finite-length construction.
Section~\ref{sec:combine} proves the combination rule before the
estimates on individual tests.

\paragraph{Reproducibility.}
The \href{https://github.com/MajesticMug/qubit-distance-lean/tree/v1.0.0}{versioned proof and companion}
include the Lean sources, a map from the statements below to the formal
declarations, and two arithmetic checks of the signs in
Lemma~\ref{lem:finite}. Neither program is needed to check the Lean proof.

\section{Codes, shadows and dual tests}\label{sec:codes}

At length $n$ label the Pauli products, modulo phases, by words
$x\in\{0,1,2,3\}^n$. Write $|x|$ for the weight and $W_x$ for the
product, using $I,X,Z,XZ$ on one site. Let $\chi(x,y)$ be their
commutation sign. It is the product of one-site signs, negative exactly
for distinct nonzero letters at that site. In particular $\chi$ is
a symmetric character pairing for the group $(\mathbb F_2^2)^n$.
Use ordinary sums over words and the three operators
\[
 (Uf)(x)=2^{-n}\sum_y\chi(x,y)f(y),\qquad
 (Tf)(x)=(-1)^{|x|}f(x),\qquad J=UTU.
\]
All three are self-adjoint involutions. Further, $J=(-1)^n TUT$.
These assertions follow by tensoring the one-site identities
$U^2=I$ and $UTU=-TUT$, obtained by multiplication of the four by
four matrices. A radial function has value $f_i$ \emph{per word} at
weight $i$, so its mass there is $v_i^{(n)} f_i$ with
$v_i^{(n)}=3^i\binom ni$. We omit the superscript when unambiguous.

\begin{lemma}\label{lem:code}
A code as in Theorem~\ref{th:main}, of length $N$, supplies a real
function $z$ on words of that length with
\begin{equation}\label{eq:primal}
 z\ge0,\quad z(x)=0\ \ (|x|<d),\quad
 Uz+z/L\ge0,\quad (Uz+z/L)(0)>0,\quad Jz\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
In the notation of Shor and Laflamme \cite{sl} and Rains
\cite[Theorem~10]{shadow}, use the normalized per-word quantities
\[
 C_y=V^*W_yV,\quad a(y)=L^{-2}|\Tr C_y|^2,\quad
 b(y)=L^{-1}\Tr(C_y^*C_y).
\]
Cauchy--Schwarz gives $b\ge a$ with equality on scalar compressions.
We verify both transforms directly. For computational basis indices
$i,j,k,l$ one has
\begin{align*}
 2^{-N}\sum_y\chi(x,y) W_y(i,j)\overline{W_y(k,l)}
     &= W_x(i,k)\overline{W_x(j,l)},\\
 2^{-N}\sum_y\chi(x,y)(-1)^{|y|}W_y(i,j)\overline{W_y(k,l)}
     &= W_{\bar x}(i,l)\overline{W_{\bar x}(j,k)},
\end{align*}
where $\bar x$ replaces each label $h$ by $3-h$. Indeed, substitute
$I,\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right),
\operatorname{diag}(1,-1),\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
on one site, then multiply. Contracting against $P_{ji}P_{kl}$
gives $b=LUa$ and
\[
 (UTa)(x)=L^{-2}\Tr(PW_{\bar x}P^{\mathsf T}W_{\bar x}^*)\ge0 ,
\]
since $P^{\mathsf T}$ is positive semidefinite. Put $z=b-a$. Then
\[
 Uz+z/L=(L-L^{-1})a,\qquad Jz=(LI-(-1)^NT)UTa .
\]
Use $a(0)=1$ and $L\ge2$.
\end{proof}

For two test functions $f,h$ on words of length $N$, set $g=Uf+Jh$.
The basic identity is
\begin{equation}\label{eq:dual}
 \pair{z}{g+f/L}=\pair{Uz+z/L}{f}+\pair{Jz}{h}.
\end{equation}
If $f,h\ge0$ everywhere and $g+f/L<0$ on $|x|\ge\gamma N$,
then $d/N<\gamma$. Otherwise the left side is negative since $z\ne0$,
while the right side is nonnegative. This already applies to any real
array satisfying \eqref{eq:primal}.

\section{One test at every length}\label{sec:combine}

Recall that $\beta=0.3168<\bmax$. We state two estimates proved
in Sections~\ref{sec:local} and~\ref{sec:far}. For radial tests write
$x=i/N$ and collect the three quantities whose signs matter into
\[
 E_i(f,h)=v_i^{(N)}\big(f_i,\ h_i,\ -g_i-f_i/L\big).
\]
Vector inequalities hold componentwise. The notation $\e^{o(N)}$ in a
bound allows a factor $\e^{\eta N}$ for every fixed $\eta>0$ once $N$
is large enough. A lower bound uses the factor $\e^{-\eta N}$.

\begin{proposition}[Local tests]\label{prop:local}
There are common constants $\rho,\sigma,C>0$ with the following
property. Fix $u\in[\del,\bmax]$ and $0<s<\rho$. For all sufficiently
large $N$ and all $L\ge2$ a radial pair has
\begin{alignat*}{2}
 E_i &\ge -\e^{o(N)} &&\quad\text{everywhere},\\
 E_i &\ge -\e^{-N\sigma} &&\quad (x>u+\rho),\\
 f_i,h_i &\ge 0 &&\quad (x\le u+\rho),\\
 E_i &\ge \exp\{-NC(x-u)^2-o(N)\} &&\quad(u+s\le x\le u+\rho).
\end{alignat*}
\end{proposition}

\begin{proposition}[Far weights]\label{prop:far}
For all sufficiently large $N$ and all $L\ge2$ a radial pair has
$f,h\ge0$, $E_i\ge-\e^{o(N)}$ everywhere and $E_i\ge\e^{-o(N)}$
on $x\ge\beta$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:main} from the two propositions]
Fix $\gamma>\del$. Choose $a>0$ so small that
$2a<\min(\rho,\gamma-\del)$, $\bmax+a<1$ and
$\epsilon:=8Ca<\sigma$. Select finitely many $u$ in $[\del,\bmax]$,
including the endpoints, with adjacent spacings at most $a/2$. For each
$u$ take the local pair with $s=a/4$ and multiply it by
$\exp(-N\epsilon u)$. Add these pairs and the far pair multiplied by
$\exp(-N\epsilon\bmax)$. All choices of centers and widths are fixed
before increasing $N$.

For $x<\del+2a$ all first and second entries are nonnegative.
For $\del+2a\le x\le\bmax+a$ there is a chosen
$u\in[x-2a,x-a]$. Indeed, the interval has length $a$ and any
truncation by the right endpoint contains that endpoint. The scaled
term has all entries at least the exponential of $N$ times
\[
 -\epsilon u-C(x-u)^2-o(1)
 \ \ge\ -\epsilon x+\epsilon a/2-o(1).
\]
A negative entry from a local term either has magnitude at most
$\exp(-N\sigma)$ or comes from a center $u'>x-a/4$, hence has
exponent per site at most $-\epsilon x+\epsilon a/4+o(1)$.
The far pair can oppose a sign only for $x<\beta<\bmax$, with
exponent at most $-\epsilon\bmax+o(1)$. These gaps are uniform.
For $x>\bmax+a$ all adverse local terms cost at most
$\exp(-N\sigma)$ each, while the far term supplies at least
$\exp(-N\epsilon\bmax-o(N))$ in every entry. Finiteness makes the
sum strictly positive in all three entries throughout $x\ge\del+2a$.

Thus the two multipliers are nonnegative even below the requested
cutoff and the third entry is positive on $x\ge\gamma$.
Apply \eqref{eq:dual} and then let $\gamma\downarrow\del$.
\end{proof}

\section{An identity with an entire parameter}\label{sec:identity}

For the local tests we work at length $n=6m$, the next strictly larger
multiple of six after $N$. Put $r=n-N$, so $1\le r\le6$. On the extra
sites let $p$ be the product of the law with probability $9/20$ of
zero and $11/60$ of each nonzero letter. The one-site layer masses are
\[
\begin{array}{c|cc}
 &0&1\\ \hline
 p&9/20&11/20\\
 Up&1/2&2/5\\
 Jp&1/20&19/20
\end{array}
\]
and $Up\le(10/9)^r p<4p$ pointwise. For any function $F$ on $n$ sites
write $F^w(x)=\sum_y w(y)F(x,y)$ with $y$ on the last $r$ sites.
By tensor factorization and symmetry, if $G=UF+JH'$ at length $n$, then
\begin{equation}\label{eq:contract}
 f=F^{Up},\qquad h=(H')^{Jp},\qquad g=G^p=Uf+Jh
\end{equation}
at length $N$. We pad the test only. No extension of a code is used.

Put
\[
 v(t)=\frac{(1+3t)^3}{t(1-t)^2},\qquad
 A(t)=\frac{(1+3t)^2}{(1-t)^2},\qquad
 \tau(s)=\frac{1-s}{1+3s}.
\]
Here $v(t)$ is a rational function, distinct from the layer sizes $v_i$.
For an entire function $B$ real on the real axis, define
\begin{equation}\label{eq:H}
 H_{2j}=0,\qquad H_{2j+1}=[t^{m-j}]\, A(t)(1-t)^{-2m}B(v(t)).
\end{equation}
Use Laurent coefficients on $0<|t|<1$, including negative indices.
Only weights between zero and $6m$ are used.

\begin{lemma}\label{lem:id}
The vector in \eqref{eq:H} satisfies $H=UH+JH$.
\end{lemma}
\begin{proof}
Write $e_s(x)=s^{|x|}$. Tensoring the one-site sum gives
$Ue_s=((1+3s)/2)^n e_{\tau(s)}$, understood by polynomial
continuation. The vector $H$ is the residue at zero of
\[
 K(s)e_s\dd s,\qquad
 K(s)=\frac{(1+3s^2)^2}{(s(1-s^2))^{2m+2}} B(v(s^2)).
\]
Indeed the kernel is even and extraction of the coefficient of $s^{-1}$
at weight $2j+1$ gives \eqref{eq:H}. The only possible finite
singularities are $0,1,-1$. Since $v(s^2)\to27$ at infinity,
the integrand is $O(|s|^{-2})$ there, including at weight $6m$.
Substitution gives
\[
 v(\tau(s)^2)=v(s^2),\qquad
 K(\tau(s))\tau'(s)=-K(s)((1+3s)/2)^n .
\]
As $\tau(0)=1$, the residue at one is $-UH$. Reflection $s\mapsto-s$
makes that at $-1$ equal to $TUH=-JH$, using $TH=-H$ and $n$ even.
The sum of the three residues vanishes. This calculation allows
essential singularities at all three points.
\end{proof}

\begin{corollary}\label{cor:short}
Every code in Lemma~\ref{lem:code} has $d\le 2\lfloor N/6\rfloor+3$.
\end{corollary}
\begin{proof}
For $B=1$, $H$ is nonnegative, positive at weight one and zero
above $2m+1$. Take $F=H'=G=H$ in \eqref{eq:contract}. All three
contracted functions vanish above $2m+1$ and $f(0)>0$ since the extra
sites allow weight one. If $d>2m+1$, the left side of \eqref{eq:dual}
vanishes and the right side is positive. Now $m=\lfloor N/6\rfloor+1$.
\end{proof}

This elementary consequence is included to exhibit the role of the
extra sites. Rains already obtained stronger finite restrictions
\cite[pp.~8--9]{shadow}.

\section{Moving the critical point}\label{sec:curve}

\subsection{A rational curve and two signs}

Put $\ell=\del/(3-3\del)$, $R=\ell^2$, $\kappa=\tau(\ell)=1-4\del/3$,
$T_*=\kappa^2$ and $d_0(t)=3\sqrt t/(1+3\sqrt t)$ for real $t>0$.
Thus $1/3<T_*<0.37$ and $d_0(R)=\del$. Let $T_j$ denote the
Chebyshev polynomial with $T_j(\cos\theta)=\cos(j\theta)$.
The two lists of signed integers $a_1,\ldots,a_{53}$ and
$p_0,\ldots,p_{127}$ in Appendix~\ref{app:data} specify
\begin{align*}
 q(w)&=\del+10^{-36}\sum_{j=1}^{53}a_j(T_j(1-2w)-1),&
 S(w)&=\frac{q(w)}{3-3q(w)},\\
 P(0)&=0,\qquad P'(z)=\alpha\sum_{j=0}^{127}p_jz^j,&
 c(t)&=\frac{v(t)-22.3}{38}.
\end{align*}
Use the curve $\Gamma$ parametrized by
$\zeta=b(\theta)\e^{\ii\theta}$, $b(\theta)=S(w)^2$,
$w=(1-\cos\theta)/2$. For $0\le\lambda\le1$ set
\begin{align}
 D_\lambda(t)&=(1-t)^{-2}\exp(\lambda P(c(t))),\nonumber\\
 X_\lambda(t)&=\tfrac13(1-tD'_\lambda(t)/D_\lambda(t))\nonumber\\
 &=\frac{1-3t}{3(1-t)}
    +\frac{\lambda(1-9t)(1+3t)^2}{114t(1-t)^3}P'(c(t)),\label{eq:X}\\
 W_\lambda(t)&=|D_\lambda(t)|(1+3\sqrt{|t|})^6/|t|.\nonumber
\end{align}
Choose the unique rational $\alpha$ making $X_1(R)=\del$.
The nonzero denominator and equality are checked in rational arithmetic.

\begin{lemma}[Finite sign calculation]\label{lem:finite}
Write $X_1(\zeta)=x(w)+\ii\sin\theta\,y(w)$, extending the quotient
at the endpoints by continuity. At $w=0$ interpret $(q-\del)/w$
as $q'(0)$. On $0\le w\le1$,
\begin{equation}\label{eq:A}
\begin{gathered}
 .14<S<.22,\quad 0<q'<1,\quad 0<(q-\del)/w<.10,\\
 0<(1+.54(S+\ell))\frac{q-\del}{wq(1-\del)}<1/2,\\
 .29<x<.41,\qquad -.001<y<-10^{-26},\\
 -.001<G:=2\left((q-x)\frac{q'}{q(1-q)}+y\right)<-10^{-26}.
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Appendix~\ref{app:signs} gives the finite computation, including
error bounds and the endpoint divisions.
\end{proof}

For $t=re^{\ii\theta}$ the definitions give
\begin{equation}\label{eq:derivatives}
 \partial_\theta\log|D_\lambda(t)|=3\Im X_\lambda(t),\qquad
 r\partial_r\log W_\lambda(t)=3(d_0(r)-\Re X_\lambda(t)).
\end{equation}
In particular $\frac{\mathrm d}{\mathrm dw}\log W_1(\zeta)=3G$
since $d_0(S^2)=q$ and $\mathrm d\log S/\mathrm dw=q'/(q(1-q))$.
Consequently
\begin{equation}\label{eq:curve}
 W_1(\zeta)<W_1(R)\qquad(\zeta\in\Gamma\setminus\{R\}).
\end{equation}

\subsection{From the curve to the sector}

\begin{lemma}\label{lem:sector}
On $[R,T_*]$ one has $X_\lambda'<0$.
If $R\le t\le T_*$ and $0<|\theta|\le\pi$ with $t\ge b(\theta)$,
then $|D_\lambda(t\e^{\ii\theta})|<D_\lambda(t)$.
\end{lemma}
\begin{proof}
It suffices to treat $\lambda=1$. Both $X_\lambda$ and
$\log|D_\lambda|$ depend affinely on $\lambda$ and the two assertions
at zero follow directly from $D_0(t)=(1-t)^{-2}$.

In the $s$ plane let $I$ be the closed region swept out by
$0\le |s|\le S(\sin^2\varphi)$ at angle $\varphi$.
The boundary squares onto $\Gamma$. Its image and that of its interior
under $\tau$ lie in the right half-plane because
$1+2\Re s-3|s|^2>0$ for $|s|\le.22$.
We claim $|\tau(s)|\ge\kappa$ on $I$, with equality only at $\ell$.
For $s=S\e^{\ii\varphi}$ on the boundary, $w=\sin^2\varphi$.
Clearing denominators, the strict inequality is equivalent to
\[
 \left(1+\frac{9\kappa^2-1}{2+6\kappa^2}(S+\ell)\right)
 \frac{S-\ell}{S}<1-\cos\varphi .
\]
The fraction in the parentheses is less than $.54$, and
$(S-\ell)/S=(q-\del)/(q(1-\del))$. Apply \eqref{eq:A} and
$\sin^2\varphi/2\le1-\cos\varphi$, checking the two real endpoints
directly. The expression $|1-s|^2-\kappa^2|1+3s|^2$ is concave in the
radius on each ray and strictly positive at zero. This proves the claim.

Substitute in \eqref{eq:X}, using $v(\tau(s)^2)=v(s^2)$, to obtain
the identity of rational functions
\begin{equation}\label{eq:cov}
 4X_\lambda(\tau(s)^2)
 =3-2X_\lambda(s^2)-3(1-X_\lambda(s^2))s-X_\lambda(s^2)/s .
\end{equation}
The only possible finite poles of $X_1(s^2)$ are $0,\pm1$.
In the first quadrant remove $I$ and $\tau(I)$. We prove that in the
remaining open region, and by continuity on its boundary,
\begin{equation}\label{eq:margin}
 \Im X_1(s^2)\le -\xi\,\frac{\Im(s^2)}{|s|^4},
 \qquad \xi=10^{-31}.
\end{equation}
Equivalently the imaginary part of $X_1(s^2)-\xi/s^2$ is nonpositive.
This holds on the axes and on the original curve by \eqref{eq:A},
since $S>.14$. For a point $\tau(s)$ on the other boundary in the
open quadrant the preimage $s=S\e^{\ii\varphi}$ has $\sin\varphi<0$.
By \eqref{eq:cov},
\[
 4\Im X_1(\tau(s)^2)=\sin\varphi\,
 \big[-3S+x(3S+1/S)+2\cos\varphi\,y(-2+(3S-1/S)\cos\varphi)\big].
\]
The bracket exceeds $1/2$ by \eqref{eq:A} (even
$-3(.22)+.29/.22-.002(2+1/.14)>.5$).
On the other hand
$|\Im\tau(s)|=4S|\sin\varphi|/|1+3s|^2\le8|\sin\varphi|$ and
$|\tau(s)|\ge\kappa>.59$. Hence
$|\Im(1/\tau(s)^2)|\le16|\sin\varphi|/.59^3$,
which proves the required boundary inequality with room to spare.
At infinity $X_1(s^2)\to1$. Apply the maximum principle for the
imaginary part on the truncated region and send its outer radius to
infinity. This proves \eqref{eq:margin}.

For $0<\theta\le\pi$ as in the lemma,
$\sqrt{t}\e^{\ii\psi/2}$ is in this exterior for $0<\psi<\theta$,
by the monotonicity of $S$ and the strict translated-curve estimate.
Thus \eqref{eq:derivatives} and \eqref{eq:margin} give the strict
angular comparison. Use conjugation for negative angles.
At $R<t<T_*$ divide the same bound for $\Im X_1(t\e^{\ii\psi})$
by $t\sin\psi$ and let $\psi\downarrow0$. This gives
$X_1'(t)\le-\xi/t^2$, also at both endpoints by continuity.
\end{proof}

\subsection{A continuum of real saddles}

\begin{lemma}\label{lem:saddles}
There is a continuous strictly decreasing choice of $\rcrit\in[R,T_*]$
with $X_\lambda(\rcrit)=d_0(\rcrit)=:\xc$. The values $\xc$ fill
$[\del,\bmax]$. Moreover $\rcrit$ minimizes $W_\lambda$ on this real
interval and
\begin{equation}\label{eq:comparison}
 W_\lambda(\zeta)< W_\lambda(\rcrit)
 \quad(\zeta\in\Gamma\setminus\{R\},\ |\zeta|\ge\rcrit).
\end{equation}
\end{lemma}
\begin{proof}
At $\lambda=0$ solve $X_0(t)=d_0(t)$ to get
$r_0=(2/\sqrt3-1)^2$, $d_0(r_0)=\bmax$. At $\lambda=1$ the solution is
$R$. On $[R,r_0]$, $X_1\le\del<\bmax\le X_0$.
Lemma~\ref{lem:sector} and strict increase of $d_0$ now give existence,
uniqueness and strict ordering. Continuity follows by compactness and
uniqueness. The radial derivative in \eqref{eq:derivatives} gives
minimality.

At zero deformation $W_0(r_0)=432$. If $S^2\ge r_0$, then
$.154<S<.22$ and $w>30S/(1+3S)-3.02$ by \eqref{eq:A}. The polynomial
\[
 (1+3S)\big[432S^2(1-S^2)^2-(1+3S)^6\big]
 +1728S^4\big[30S-3.02(1+3S)\big]
\]
is positive. Indeed, its coefficients in $S-.154$ through degree four
are positive and the last three exceed $23000,-5700,-900$ respectively.
Now $|1-\zeta|^2=(1-S^2)^2+4S^2w$ gives $W_0(\zeta)<432$.

For each fixed $\zeta$ in \eqref{eq:comparison}, the allowed $\lambda$
form an interval ending at one. The function
$\log W_\lambda(\rcrit)-\log W_\lambda(\zeta)$ is concave there,
being the minimum of affine functions over $[R,T_*]$.
It is positive at one by \eqref{eq:curve}. At the other endpoint use
the preceding comparison if the endpoint is zero, and use
Lemma~\ref{lem:sector} at $t=\rcrit=|\zeta|$ otherwise.
\end{proof}

\section{Uniform local tests}\label{sec:local}

Write $n=6m$, $x=i/n$. In this section $x$ uses the padded denominator
until we return to $N$. Take $B(v)=\exp(m\lambda P((v-22.3)/38))$ in
\eqref{eq:H}, and multiply $H$ by $W_\lambda(\rcrit)^{-m}$.
Thus before normalization the generating function is $A(t)D_\lambda(t)^m$.

\subsection{The common interval}

There exists $\rho_0>0$, independent of $\lambda$, on which the
following construction works for $0\le x\le \xc+\rho_0$.
Use $t=\tn(x)$ defined by $X_\lambda(t)=x$ and put $s=\sqrt t$.
The two quantities
\begin{equation}\label{eq:y}
 y_\pm=\tfrac14(3-2x\mp (3(1-x)s+x/s))
\end{equation}
satisfy $-10\le y_+\le \xc$ and $1/2\le y_-\le10$.

Indeed Lemma~\ref{lem:sector} gives a common negative upper bound
on $X_\lambda'$ on $[R,T_*]$ by compactness. It persists on a slightly
larger interval. By \eqref{eq:cov}, $X_\lambda(\tau(\sqrt{\rcrit})^2)=0$.
This point lies in $[1/3,T_*]$. Thus $t$ runs from that zero down to
$\rcrit$ as $x$ runs from zero to $\xc$ and extends uniformly a little
further. The image $\tau(s)^2$ remains in the enlarged interval after
decreasing $\rho_0$ if necessary. As $\tau$ is a decreasing involution,
$y_+=X_\lambda(\tau(s)^2)$ is decreasing in $x$, with value $\xc$
at zero. We can require $.14<s<.62$ and $x<.32$, which give all the
other asserted bounds. In particular
\[
 \nu(t)=-3tX_\lambda'(t)
\]
is bounded above and bounded away from zero throughout.

\subsection{Coefficient contours}

For such $t$ use the positively oriented contour
\begin{equation}\label{eq:path}
 \zeta=q_t(\theta)\e^{\ii\theta},\qquad
 q_t(\theta)=\max\{t,b(\theta)-(R-t)_+\},\qquad -\pi\le\theta\le\pi .
\end{equation}
It stays in a compact subannulus of $0<|\zeta|<1$ and is piecewise
smooth, with bounded length. It winds once around zero. Define
\[
 \Phi(\zeta)=\log D_\lambda(\zeta)-(1-3x)\log\zeta
\]
using the real branches at $t$ and continuous continuation on the
parametrized path. Its real part is single-valued.

For $x\le\xc$ the real part has its unique maximum at $\theta=0$.
In fact $t\ge\rcrit$, so the circular part is covered by
Lemma~\ref{lem:sector}. On the other part $\zeta\in\Gamma$ and
$q=|\zeta|\ge t$. There
\[
 \Re\Phi(\zeta)=\log W_\lambda(\zeta)+3x\log q-6\log(1+3\sqrt q).
\]
The first term is strictly less than $\log W_\lambda(t)$ off the
positive axis by Lemma~\ref{lem:saddles}. The remaining terms together
have logarithmic derivative $3(x-d_0(q))\le0$, since $x\le\xc$.

Here is the uniform extension past the maximum of the weighted sequence.
At zero angle, $q_t-t=O(\theta^2)$ and $q_t'=O(|\theta|)$ where defined,
including when $t<R$. These follow from $b(0)=R$, $b'(0)=0$
and \eqref{eq:path}. The logarithmic derivatives of $\Phi$ at $t$
are $0$ and $\nu(t)$ in orders one and two. Uniform Taylor expansion
on a neighborhood of the compact real interval gives
\begin{equation}\label{eq:phase}
 \Phi(\zeta)-\Phi(t)=-\nu(t)\theta^2/2+O(|\theta|^3),\qquad
 \frac{\dd\zeta}{\ii\zeta}=(1+O(|\theta|))\dd\theta .
\end{equation}
Thus on a fixed angular neighborhood the real part decreases from
its maximum by at least $c\theta^2$ for some $c>0$.
Off that neighborhood the strict gap for $x\le\xc$ has a positive
minimum by compactness. Continuity of \eqref{eq:path}, including at
$t=R$, preserves half that gap for $x\le\xc+\rho_0$ after a common
decrease of $\rho_0$. This order of choices matters since the
curvature at $R$ can be small.

Consequently, for a uniformly bounded measurable amplitude $a_m(\theta)$ with
$a_m(\theta)=a_*+o(1)$ uniformly on $|\theta|\le m^{-2/5}$, we have
\begin{equation}\label{eq:gauss}
 \frac1{2\pi\ii}\int
 \e^{m(\Phi(\zeta)-\Phi(t))}a_m(\theta)\frac{\dd\zeta}{\zeta}
 =\frac{a_*+o(1)}{\sqrt{2\pi m\nu(t)}} .
\end{equation}
The integral is over \eqref{eq:path}. On the indicated small interval
the exponent error is $O(m^{-1/5})$. Substitute
$\theta=z/\sqrt{m\nu(t)}$ and integrate the Gaussian.
The complement costs $O(\exp(-c' m^{1/5}))$ for some $c'>0$.
All errors here are absolute, including when $a_*=0$.

\subsection{A multiplier with a product formula}

Choose a real polynomial $Q$ and put $M f_i=(i/n)f_i$. Define
\[
 G=Q(\e^M)H,\qquad F=UQ(\e^M)UH,\qquad H'=JQ(\e^M)JH.
\]
Lemma~\ref{lem:id} gives $G=UF+JH'$. We use $\e^M$ so that each
monomial of $Q$ acts by a product of one-site matrices. For $k=i+j$,
$0\le j\le6$, $k\le n$, set
\begin{equation}\label{eq:amp}
 A_i=\frac{A(t)}{\sqrt{t}\sqrt{2\pi m\nu(t)}}\,
       \left(\frac{D_\lambda(t)t^{-(1-3x)}}{W_\lambda(\rcrit)}\right)^m .
\end{equation}
Then uniformly on the common interval, with $Q$ fixed,
\begin{align}
 G_k/A_i&=s^j\one_{k\ {\rm odd}}Q(\e^x)+o(1),\nonumber\\
 F_k/A_i&=\tfrac12s^j\big[Q(\e^{y_+})-(-1)^kQ(\e^{y_-})\big]+o(1),\label{eq:shifts}\\
 H'_k/A_i&=\tfrac12s^j\big[Q(\e^{y_-})-(-1)^kQ(\e^{y_+})\big]+o(1).\nonumber
\end{align}

To verify these estimates take $z=\sqrt{q_t(\theta)}\e^{\ii\theta/2}$
on the path. The factor for weight $k$ in the coefficient integral for
$H$, apart from $A(\zeta)D_\lambda(\zeta)^m\zeta^{-m}$ and the
normalization, is $(z^k-(-z)^k)/(2z)$. This is single-valued in $\zeta$
even across the cut. For a monomial of degree $l$, put $a=\e^{l/n}-1$.
A direct one-site computation gives
\begin{equation}\label{eq:product}
 \frac{(U\e^{lM}U e_z)_k}{z^k}
 =\big(1+\tfrac34(1-z)a\big)^{n-k}
  \big(1+\tfrac14(1-1/z)a\big)^k .
\end{equation}
For $J$ in both places replace $z$ by $-z$ on the right since
$J\e^{lM}J=TU\e^{lM}UT$. All these ratios are bounded on the
compact annulus for fixed $l$. As $n\to\infty$ and $\theta\to0$,
the right side is $\exp(l y_+)+o(1)$, and at $-z$ it is
$\exp(l y_-)+o(1)$. Indeed $a=l/n+O(n^{-2})$, $k/n=x+O(1/n)$
and the logarithm of each factor has a uniform quadratic remainder.

In each integral extract the common factor $z^i=\zeta^{i/2}$
using the chosen branch. Together with $\zeta^{-m}$ this is
$\zeta^{-m(1-3x)}$. Apply \eqref{eq:gauss} to the remaining amplitude,
including $A(\zeta)z^j/(2z)$ and the two evaluations of the multiplier.
The finite sum over $l$ gives \eqref{eq:shifts}. The computation uses
only $x$ in the common interval, so it includes shifts for which $k/n$
itself lies outside it.

\subsection{Layer sizes and the entire remaining tail}

Let $B_{n,i}(p)=\binom ni p^i(1-p)^{n-i}$ and
$p=d_0(t)$. The exponential factor in \eqref{eq:amp}, including the
layer size, is exactly
\begin{equation}\label{eq:binomial}
 v_i^{(n)}
 \left(\frac{D_\lambda(t)t^{-(1-3x)}}{W_\lambda(\rcrit)}\right)^m
 =B_{n,i}(p)\left(\frac{W_\lambda(t)}{W_\lambda(\rcrit)}\right)^m .
\end{equation}
It is at most one. Indeed the derivative of
$\log(D_\lambda(t)t^{-(1-3x)})$ with respect to $\log t$
is $3(x-X_\lambda(t))$, changing from negative to positive at
$\tn(x)$. Replacing $t$ by $\rcrit$ can only increase the left side,
giving $B_{n,i}(\xc)$.

For the reverse bound near $x=\xc$ the ratio of $W$'s is at least one,
also in the short extension below $R$ by the same derivative signs.
The inverse derivative bound implies $|p-x|\le C_1|x-\xc|$.
At $x=i/n$ the mode of the binomial with parameter $x$ is $i$
by the consecutive-term ratio. Therefore, with natural logarithms,
\[
 B_{n,i}(p)\ge(n+1)^{-1}\e^{-n\KL(x\Vert p)},\qquad
 \KL(x\Vert p)=x\log\frac xp+(1-x)\log\frac{1-x}{1-p}
 \le\frac{(x-p)^2}{p(1-p)}.
\]
Use continuous endpoint conventions and $\log y\le y-1$.
The prefactor in \eqref{eq:amp} is bounded above and below by
positive constants times $n^{-1/2}$. This proves
\begin{equation}\label{eq:rates}
 v_i^{(n)} A_i\le O(1),\qquad
 v_i^{(n)} A_i\ge n^{-O(1)}\exp(-Cn(x-\xc)^2)
\end{equation}
for a common $C$ on the indicated interval.

Fix $0<\rho<\rho_0$. For $x\ge\xc+\rho$ return to the one contour
\eqref{eq:path} with $t=\rcrit$. At every point other than $\rcrit$,
$W_\lambda(\zeta)<W_\lambda(\rcrit)$ by
Lemmas~\ref{lem:sector} and~\ref{lem:saddles}. Take absolute values
in the coefficient integrals. Formula \eqref{eq:product} still gives
bounded amplitudes and \eqref{eq:binomial} applies with $|\zeta|$
in the radial factors and $|D_\lambda(\zeta)|$ in place of $D_\lambda(t)$.
Thus, up to a constant depending on $Q$, the weighted integrands are
bounded by the exponential of $n$ times
\begin{equation}\label{eq:tail}
 \tfrac16\log\frac{W_\lambda(\zeta)}{W_\lambda(\rcrit)}
   -\KL\big(x\Vert d_0(|\zeta|)\big).
\end{equation}
Here $B_{n,i}(x)\le1$. The divergence is nonnegative, with equality
only at coincident arguments, by strict concavity of the logarithm.
The first term can be zero only at $\zeta=\rcrit$, where the second
is strictly negative. By compactness in $\lambda,\theta,x$, including
$x=1$, \eqref{eq:tail} is bounded above by $-2\sigma$ for a common
$\sigma>0$ independent of $Q$. This gives
\begin{equation}\label{eq:remote}
 v_i^{(n)}\big(|G_{i+j}|+|F_{i+j}|+|H'_{i+j}|\big)\le O_Q(\e^{-2n\sigma})
 \qquad (x\ge\xc+\rho).
\end{equation}
It is essential here to use the whole deformed contour, since the
circular bound where $|\zeta|<b(\theta)$ was never established.

\subsection{Choice of polynomial and contraction}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Fix the desired center $u=\xc$ and width $0<s'<\rho$ (the $s$ of the
proposition). Choose $Q$ so that $Q(\e^y)$ is within $\varepsilon$
of $1$ for $y\in[-10,u]\cup[1/2,10]$ and within $\varepsilon$ of
$-8$ for $y\in[u+s'/2,u+\rho]$. Such a polynomial exists by continuous
interpolation in $\e^y$ on the gaps and polynomial approximation on
$[\e^{-10},\e^{10}]$. The width is fixed before the approximation.

By \eqref{eq:y} and \eqref{eq:shifts}, $F_{i+j}/A_i$ and $H'_{i+j}/A_i$
equal $s^j\one_{i+j\ {\rm odd}}$ to within $\varepsilon+o(1)$
throughout the common interval. On $u+s'/2\le x\le u+\rho$,
$G_{i+j}/A_i$ equals $-8s^j\one_{i+j\ {\rm odd}}$ to the same accuracy.
For any of the three padding measures $w=p,Up,Jp$, put
\[
 B_w=\sum_y w(y)s^{|y|}\one_{i+|y|\ {\rm odd}} .
\]
Each is uniformly bounded below by a positive constant.
Indeed $r$ takes only six values, every word has positive mass,
and either weight zero or weight one suffices. Also $B_{Up}\le4B_p$.
After \eqref{eq:contract}, the leading values of $(f_i,h_i)/A_i$ are
$(B_{Up},B_{Jp})$, and that of $(-g_i-f_i/L)/A_i$ on the smaller
interval is at least $8B_p-4B_p/L\ge6B_p$. All total padding masses
are at most one. We can therefore fix $\varepsilon$ small enough, then
take $n$ sufficiently large, to retain positive lower bounds in these
comparisons uniformly in $L\ge2$.

Finally $i/N-x\in[0,6/n]$ and
$1\le v_i^{(n)}/v_i^{(N)}\le n^6$ by cancellation of factorials.
If $i/N\le u+\rho$ then $x\le u+\rho$, and $i/N\ge u+s'$ implies
$x\ge u+s'/2$ for large $n$. The difference between $n(x-u)^2$
and $N(i/N-u)^2$ is bounded. Thus \eqref{eq:rates} gives the required
lower bounds and the global size bound on this part of the test.
If $i/N>u+\rho$ but $x\le u+\rho$, the three signs are already
favorable for large $n$. In all other cases beyond $u+\rho$ use
\eqref{eq:remote}, absorbing the fixed factors into the spare exponent
$\sigma$. This proves the proposition.
\end{proof}

\section{A finite Fourier test}\label{sec:far}

We work directly at length $n=N\ge409\,600\,000$ with the per-word
normalization of Section~\ref{sec:codes}. We first find $F_0\ge0$
with $UF_0+F_0/L<0$ at every weight $i\ge\beta n$. The negative values of $UF_0$ must
dominate the positive summand $F_0/L$. The construction begins with
a probability whose transform is exponentially small in total mass.
Averaging spreads enough of that probability over the middle layers.
An explicit mixture of product measures covers the last layers.

Denote Hamming adjacency by $\mathcal A$, write $w$ for the weight
function, set $\mathcal S=3n-4w$, and put
$D=U\operatorname{diag}(w)U=(3nI-\mathcal A)/4$.
Indeed a nonzero character has sum $-1$ on the three nonzero letters,
whereas the trivial one has sum three. Thus $U\mathcal A U$ is
multiplication by $\mathcal S$. Write $\|a\|_1=\sum_x|a(x)|$
and $B_{n,i}(s)=\binom ni s^i(1-s)^{n-i}$.

\subsection{An explicit frequency window}

\begin{lemma}\label{lem:seed}
For $\eta_0=.31665$ and $\xi=.9999$ there is a radial probability
$a$ with $Ua\ge0$, $U((\eta_0n-w)a)\ge0$ and $\|Ua\|_1\le\xi^n$.
\end{lemma}

\begin{proof}
Put $t=.2787$, $h=\lfloor .18899 n\rfloor$, and use the radial function
$c_i=t^i p_{i-h}$ where $p_j=\max(0,j(4097-j))$.
As $.00001n\ge4096$, its support lies in $[.18899n,.189n]$.
On that interval $i/(nt)$ and $3(1-i/n)t$ exceed $.678$.
Since $p_j\ge4096$ for $1\le j\le4096$, there
$p_{j-1}+p_{j+1}=2p_j-2\ge(2-2/4096)p_j$.
Consequently on the support
\[
 (\mathcal A c)_i=i c_{i-1}+2i c_i+3(n-i)c_{i+1}
 \ge n c_i\big[.37798+.678(2-2/4096)\big]
 >(3-4\eta_0)n c_i .
\]
Off it the weak inequality is immediate. Let $R_1=Uc$ and normalize
$a=R_1^2/\|c\|_2^2$. Then $a$ is a probability since $U$ is orthogonal.
Both $R_1$ and $(\eta_0 n-w)R_1$ have nonnegative transforms, the
second by the adjacency comparison. Products of such functions have
nonnegative transforms by the character product law. This proves both
positivity claims.

Finally $\|Ua\|_1=2^n a(0)\le 2^{-n}\sum_{i\le.189n}v_i$ by
Cauchy--Schwarz. For $z=189/(3\cdot811)<1$ the sum is bounded by
$(1+3z)^n z^{-.189n}$ by the binomial theorem. The estimate
$\|Ua\|_1\le\xi^n$ now follows by raising the comparison of the
two bases to the thousandth power and clearing denominators,
\[
  3^{189}1000^{1000} < (2\xi)^{1000}189^{189}811^{811}.
\]
\end{proof}

\subsection{Filling the middle layers}

\begin{lemma}\label{lem:smooth}
There is a radial probability $b$ with $0\le Ub\le Ua$ and
$v_i b_i\ge 1/(100000 n^2)$ for $\beta n\le i\le3n/4$.
\end{lemma}
\begin{proof}
Solve $(I+4nD)b=a$. In the character basis this divides by
$1+4nw$, proving existence, uniqueness and the transform inequalities.
Symmetry gives radiality. At a negative minimum of $b$, $Db\le0$
since $\mathcal A$ has row sum $3n$. The equation excludes such a
minimum. Summing the equation gives total mass one.

For a specified $i$ in the range, test with
$\varphi=(n+w)\one_{w\le i}$. We have $Dw=w-3n/4$ by counting neighbors.
At $w<i$ all neighbors lie below or at $i$, so
$(I+4nD)\varphi=n+w+4n(w-3n/4)\le0$. At $w>i$ it is
nonpositive as well. At $w=i$ it is at most
$(1+3n^2)2n\le10n^3$. On the other hand the mean weight under $a$ is
at most $\eta_0 n$ by the second transform inequality at zero. Thus
\[
 10n^3v_i b_i\ \ge\ \pair{b}{(I+4nD)\varphi}
 =\pair{a}{\varphi}\ge n(1-\eta_0/\beta)>10^{-4}n .
\]
\end{proof}

\subsection{The last layers and the finite bound}

Let $p_s$ be the product probability of nonzero density $s$, with each
nonzero letter equally likely. Set
\[
 P_1=\sum_{j=0}^n p_{\max(3/4,j/n)},\qquad C_1=(n+1)p_{1/2}-P_1.
\]
Here $v_i(p_s)_i=B_{n,i}(s)$ and $(Up_s)_i=2^{-n}(1-4s/3)^i$.
Since $|1-4s/3|\le1/3$ on $3/4\le s\le1$,
\[
 0\le v_i(UC_1)_i\le 2(n+1)2^{-n}\binom ni,\qquad
 v_i(C_1)_i\le(n+1)2^{-n}\binom ni-v_i(P_1)_i.
\]
For $i\ge3n/4$, $v_i(P_1)_i\ge1/(n+1)$ by the mode of its
$j=i$ summand, including $i=n$. In this range
$2^{-n}\binom ni\le(2/3^{3/4})^n\le\xi^n$ since
$\binom ni 3^i\le4^n$.

\begin{proof}[Proof of the finite-length theorem]
Define
\[
 R_2=20000(\eta_0n-w)a+a-b,\qquad
 G_0=n^5 R_2+C_1,\qquad F_0=UG_0 .
\]
Lemmas~\ref{lem:seed} and~\ref{lem:smooth} give $UR_2\ge0$ and hence
$F_0\ge0$. The transform cost satisfies
\[
 n^5\|UR_2\|_1=n^5 2^n R_2(0)
 \le n^5(20000\eta_0n+1)\|Ua\|_1
 \le n^7\xi^n\le n^{-2}.
\]
Indeed $9\log n\le n/10000$ at the stated cutoff
(where $\log n<30$), and the right side then grows faster.
Use $\log\xi\le-1/10000$.

For $i\ge\beta n$, $20000(\eta_0n-i)+1\le1-3n$, so
$(R_2)_i\le-b_i$. The preceding inequalities give
\[
 v_i(G_0+F_0/L)_i\le n^{-2}+
 \begin{cases}
  3(n+1)-n^3/100000,&\beta n\le i\le3n/4,\\
  3(n+1)\xi^n-1/(n+1),&3n/4<i\le n .
 \end{cases}
\]
Since $\xi^n\le n^{-9}$, both lines give
\begin{equation}\label{eq:marginfar}
 v_i(G_0+F_0/L)_i\le -1/(2(n+1))\qquad (i\ge\beta n).
\end{equation}
Now $UF_0=G_0$. Apply \eqref{eq:dual} with $f=F_0$ and $h=0$.
Only the ordinary transform inequality is needed.
\end{proof}

\subsection{Positive margins for the asymptotic proof}

\begin{proof}[Proof of Proposition~\ref{prop:far}]
For the sum of tests in Section~\ref{sec:combine}, both multipliers
must have strictly positive layer masses on the tail.
The preceding functions $G_0,F_0$ have polynomially bounded $\ell^1$ norms by
their definitions and the transform cost estimate. Put
\[
 E=b+P_1,\qquad F_1=E+(I-T)Ub,\qquad H_1=E.
\]
Both are nonnegative everywhere, with layer masses at least
$1/(100000n^2)$ on the tail. Crucially,
\[
 UF_1+JH_1=UE+b+JP_1 .
\]
The $Jb$ terms cancel. For $3/4\le s\le1$ one has
$Jp_s=p_{3/2-s}$ and $\|Up_s\|_1=((1+3|1-4s/3|)/2)^n\le1$.
Thus $\|UF_1+JH_1\|_1+\|F_1\|_1+\|H_1\|_1=O(n)$.
Take $f=F_1+n^4 F_0$ and $h=H_1$.
Equation~\eqref{eq:marginfar} dominates that entire cost at every
required layer. This proves Proposition~\ref{prop:far} and completes
the argument for Theorem~\ref{th:main}.
\end{proof}

\appendix
\section{Reproducing the finite inequalities}\label{app:signs}

The supporting programs use integers and exact fractions. Run each in
the companion directory with Python 3.12 and no third-party packages.
Their only shared input is the two arrays in Appendix~\ref{app:data}.
Their assertions concern Lemma~\ref{lem:finite}. The asymptotic argument
does not use sampled approximations to a stationary point or the solution
of an optimization problem.

\subsection{A verifier on 64 intervals}

The program \pin{rational\_upper.py} expands
$T_0=1,T_1=c,T_{j+1}=2cT_j-T_{j-1}$ in $c=\cos\theta$.
If $q=\sum d_j c^j$, the coefficients of $c^{j-1}$ in the derivative
with respect to $w$ and the secant $(q-\del)/w$ are respectively
$-2j d_j$ and $-2\sum_{k\ge j} d_k$ for $j\ge1$.
This cancels the endpoint division exactly. Use
$c=(63-2i+z)/64$ for $i=0,\ldots,63$ and $-1\le z\le1$.

With $B=2^{248}$ a pair $(a,e)$ represents an enclosure
$|Bf-\sum_{j<30}a_j z^j|\le e$. Use the sum of absolute coefficients
$|a|_1$ to bound a polynomial. Enclose a constant by rounding down
and charging one unit when inexact. Add by adding coefficients and
errors. For a product $(a,e)(b,f)$ form the full convolution.
Before division by $B$, the error is bounded by
$|a|_1 f+|b|_1 e+ef$ plus the absolute sum of discarded coefficients.
Divide the error upwards by $B$ and add one unit for each rounded
coefficient retained. Integer division uses the same rounding rule.

For a reciprocal require $g=2|a_0|-|a|_1-e>0$. Find a trial polynomial
$Q$ by formal inversion with rounded coefficients. Bound
$|1-fQ|\le h/B$ by a new product enclosure, where $f$ is the
function being inverted. Since $|f|\ge g/B$, the absolute error is
at most $h/g$, so charge $\lceil Bh/g\rceil$ units.
Enclose each final range by the constant coefficient plus or minus
the absolute sum of the others and the error. If inconclusive,
substitute $(z\pm1)/2$ by binomial expansion for both halves,
retaining the error and adding a unit per coefficient. Every test
must succeed within ten such subdivisions.

For the complex calculations represent $a+\ii\sin\theta\,b$ by
$(a,b)$, multiplying with $(\ii\sin\theta)^2=c^2-1$.
Inversion uses the conjugate divided by $a^2+(1-c^2)b^2$.
This computes $y$ continuously even at $\sin\theta=0$. The 128
coefficients of $P'$ are combined in adjacent pairs, squaring the
argument at each stage. Substitution in \eqref{eq:X} and \eqref{eq:A}
gives the strict comparisons of Lemma~\ref{lem:finite} on every interval.

As a sensitivity check the same program lowers $\del$ by
$2\cdot10^{-23}$ and recomputes $\alpha$. At the new positive endpoint
one obtains $10^{-24}<y(0)=RX_1'(R)<10^{-22}$, by differentiating
along $\Gamma$ at angle zero. This rules out that choice of
deformation for the smaller rational. It gives no lower bound on code
distance.

\subsection{A second enclosure without subdivisions}

The program \pin{fourier\_check.py} uses $z=\e^{\ii\theta}$ and
Laurent polynomials of orders $-150$ through $150$ scaled by $2^{180}$.
The same absolute coefficient and product error estimates work since
$|z^k|=1$. For each $T_j-1$ its value, derivative with respect to $w$,
and secant are
\[
 \tfrac12(z^j+z^{-j})-1,\qquad
 -2j\sum_{a=0}^{j-1}z^{1-j+2a},\qquad
 -2\sum_{|k|<j}(j-|k|)z^k .
\]
These identities follow from the geometric series and its squared
modulus. For reciprocals a trial polynomial $Q$ is checked by bounding
$|1-Qf|\le r<1$. The error in $Q$ is then at most
$r\|Q\|_1/(1-r)$, with the norm of its unscaled coefficients.
The resulting bounds on the whole circle include
\[
 .291<x<.376,\quad -130<10^{25}y<-20,\quad
 -174<10^{25}G<-51,\quad 0<(q-\del)/w<3/40 .
\]
The last inequality yields the radial bounds directly. Both verifiers
fail on an unresolved comparison.

\paragraph{Scope of verification.}
The two programs check the finite inequalities. The Lean theorem
\pin{Copositive.Paper10.qubit\_distance} proves Theorem~\ref{th:main}
from isometries and scalar compression. Its proof includes a Fourier
enclosure computed in the kernel, independently of the Python outputs.
The formal proof uses alternating moments for the cancellation in
Lemma~\ref{lem:id} and tracks explicit constants in Section~\ref{sec:far}.
In the same namespace, \pin{tail\_distance} proves the
\hyperref[th:finite]{finite-length theorem} and \pin{tail\_limsup}
its asymptotic consequence. Lean uses a rescaled test with both
multipliers positive on the tail. The shorter proof above stops at
\eqref{eq:marginfar}, where the second multiplier can still be zero.

\paragraph{Authorship and availability.}
Javier Capello directed the project and selected the results for
publication. AI agents in Codex developed the arguments, wrote and
checked the programs and formal proofs, reviewed the literature and
drafted the text. The paper is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The \href{https://github.com/MajesticMug/qubit-distance-lean/releases/tag/v1.0.0}{source release}
includes the MIT-licensed code and reproduction instructions.
\begin{center}
\href{https://github.com/MajesticMug/qubit-distance-lean/tree/v1.0.0}{\texttt{github.com/MajesticMug/qubit-distance-lean}}
\enspace$\cdot$\enspace \texttt{v1.0.0}
\end{center}

\clearpage
\section{Integer data}\label{app:data}
The indices in each column specify the order of coefficients. Signs
are part of the data. The two lists correspond to \pin{D\_WEIGHTS}
and \pin{P\_DERIVATIVE} in the companion.
\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{r@{\quad}r@{\qquad}r@{\quad}r}\toprule
$j$ & $a_j$ & $j$ & $a_j$\\ \midrule
1 & \texttt{-35942167674241612906956005420210708} & 28 & \texttt{39798100712130605275}\\
2 & \texttt{4947857555231281432260339173775570} & 29 & \texttt{-12586112043322130657}\\
3 & \texttt{-931814252404854339750698912047974} & 30 & \texttt{3987446528977972565}\\
4 & \texttt{204546163066003498249304373599150} & 31 & \texttt{-1265381487529105994}\\
5 & \texttt{-49103995031311117299525329273708} & 32 & \texttt{402184679444449151}\\
6 & \texttt{12495511856390557987011629603906} & 33 & \texttt{-128016325868494494}\\
7 & \texttt{-3312331574188153702417558924399} & 34 & \texttt{40804029862530621}\\
8 & \texttt{904942255919532475673815175427} & 35 & \texttt{-13022788429505837}\\
9 & \texttt{-253033718828157644240121303981} & 36 & \texttt{4161370985733752}\\
10 & \texttt{72062878868336581463903711199} & 37 & \texttt{-1331285805458009}\\
11 & \texttt{-20831274551126827537650398792} & 38 & \texttt{426365255199250}\\
12 & \texttt{6096414852665933018626775074} & 39 & \texttt{-136692049894672}\\
13 & \texttt{-1802754102594805432967763539} & 40 & \texttt{43866484568974}\\
14 & \texttt{537821680460732244606961972} & 41 & \texttt{-14090597258257}\\
15 & \texttt{-161678704774849724647201126} & 42 & \texttt{4530158143188}\\
16 & \texttt{48927648600536347904869039} & 43 & \texttt{-1457694428702}\\
17 & \texttt{-14893411451951574497886949} & 44 & \texttt{469431068447}\\
18 & \texttt{4557043483650956451588448} & 45 & \texttt{-151291157866}\\
19 & \texttt{-1400808702531881206097252} & 46 & \texttt{48795173500}\\
20 & \texttt{432390224347988311701665} & 47 & \texttt{-15748817932}\\
21 & \texttt{-133967339225724391761037} & 48 & \texttt{5086439461}\\
22 & \texttt{41648280573799951735853} & 49 & \texttt{-1643851061}\\
23 & \texttt{-12987914644607126939644} & 50 & \texttt{531596735}\\
24 & \texttt{4061736754851716031520} & 51 & \texttt{-172013549}\\
25 & \texttt{-1273543740295604643240} & 52 & \texttt{55692076}\\
26 & \texttt{400273853769138212447} & 53 & \texttt{-18041183}\\
27 & \texttt{-126084982161340652414} &  & \\
\bottomrule\end{tabular}\end{center}
\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{r@{\quad}r@{\qquad}r@{\quad}r}\toprule
$j$ & $p_j$ & $j$ & $p_j$\\ \midrule
0 & \texttt{-53538341038432835192844053702633356} & 16 & \texttt{-2367779439951860180852592789854}\\
1 & \texttt{14942439320700838158410457120862551} & 17 & \texttt{1486120324322151526352767014302}\\
2 & \texttt{-5891169347284399009466200879626400} & 18 & \texttt{-936899007601648104738764092630}\\
3 & \texttt{2701580419866053876605333373827423} & 19 & \texttt{593011675083595538540553523094}\\
4 & \texttt{-1349054320527282093846288980677209} & 20 & \texttt{-376702956624405295744649999216}\\
5 & \texttt{711623650650366588762414941746531} & 21 & \texttt{240080400298489299510806517410}\\
6 & \texttt{-390037435907450549977406817143461} & 22 & \texttt{-153465843792121667260055512454}\\
7 & \texttt{219914689325695195041751518476354} & 23 & \texttt{98368321675012563681248222564}\\
8 & \texttt{-126725048978994474817115836169049} & 24 & \texttt{-63210848594238938754288278930}\\
9 & \texttt{74298572179766618485974097007515} & 25 & \texttt{40713295267864147765911571168}\\
10 & \texttt{-44178074756242315155583201766010} & 26 & \texttt{-26279316851511116429064924445}\\
11 & \texttt{26576643721625188958652461681108} & 27 & \texttt{16996444297278114532163622910}\\
12 & \texttt{-16146017968680458496173759039448} & 28 & \texttt{-11013066094390193873975173517}\\
13 & \texttt{9891944691787085636669511886682} & 29 & \texttt{7148428832734088767636572382}\\
14 & \texttt{-6104561779034449638465752020528} & 30 & \texttt{-4647467916259027360823611325}\\
15 & \texttt{3791262030495716932478598624750} & 31 & \texttt{3026087722138413150042230523}\\
\bottomrule\end{tabular}\end{center}
\clearpage\subsection*{Derivative coefficients, indices 32 through 127}
\begin{center}\small\renewcommand{\arraystretch}{0.93}
\begin{tabular}{r@{\quad}r@{\qquad}r@{\quad}r}\toprule
$j$ & $p_j$ & $j$ & $p_j$\\ \midrule
32 & \texttt{-1973176025314588236624466619} & 80 & \texttt{-5623843108019315213}\\
33 & \texttt{1288346843536131450940524412} & 81 & \texttt{3768214424149358985}\\
34 & \texttt{-842265498761892419307361376} & 82 & \texttt{-2525420970493701466}\\
35 & \texttt{551294754777875910643230187} & 83 & \texttt{1692877135459070856}\\
36 & \texttt{-361251140426034732156233542} & 84 & \texttt{-1135032710087161201}\\
37 & \texttt{236973192818925886627842690} & 85 & \texttt{761167914078217375}\\
38 & \texttt{-155607293283381193704977480} & 86 & \texttt{-510551639350200309}\\
39 & \texttt{102277315029943651578836014} & 87 & \texttt{342518475966519149}\\
40 & \texttt{-67286332644122389625326790} & 88 & \texttt{-229832553838255482}\\
41 & \texttt{44305083854830860605891587} & 89 & \texttt{154248320712124358}\\
42 & \texttt{-29197237131529687862022808} & 90 & \texttt{-103540180841964635}\\
43 & \texttt{19256394487558080195501416} & 91 & \texttt{69514473199638263}\\
44 & \texttt{-12709774602898157048129825} & 92 & \texttt{-46678589027060256}\\
45 & \texttt{8394909512336957020996578} & 93 & \texttt{31349798233391737}\\
46 & \texttt{-5548761316231567175673182} & 94 & \texttt{-21058370195373017}\\
47 & \texttt{3669993728648075020701147} & 95 & \texttt{14147712215163973}\\
48 & \texttt{-2428913382217244115052560} & 96 & \texttt{-9506434473948454}\\
49 & \texttt{1608514738932516268526518} & 97 & \texttt{6388775880250323}\\
50 & \texttt{-1065844658345885021362349} & 98 & \texttt{-4294225180605872}\\
51 & \texttt{706657181443608167179066} & 99 & \texttt{2886807321776900}\\
52 & \texttt{-468770571434024084498276} & 100 & \texttt{-1940954259727142}\\
53 & \texttt{311128519344414480664236} & 101 & \texttt{1305196971027229}\\
54 & \texttt{-206604094923055247314867} & 102 & \texttt{-877806592669825}\\
55 & \texttt{137261833008880114741538} & 103 & \texttt{590449080667099}\\
56 & \texttt{-91235738071227193803366} & 104 & \texttt{-397215087136502}\\
57 & \texttt{60670483658673474172822} & 105 & \texttt{267256063113879}\\
58 & \texttt{-40362727062085317854879} & 106 & \texttt{-179840229883101}\\
59 & \texttt{26863819577396392299892} & 107 & \texttt{121032643404023}\\
60 & \texttt{-17886822320211531272731} & 108 & \texttt{-81465464902883}\\
61 & \texttt{11914368829397004658901} & 109 & \texttt{54840184521485}\\
62 & \texttt{-7939183222478006491116} & 110 & \texttt{-36921355795797}\\
63 & \texttt{5292274040667892848557} & 111 & \texttt{24860438586615}\\
64 & \texttt{-3529112950569252530095} & 112 & \texttt{-16741386259655}\\
65 & \texttt{2354185999096162477340} & 113 & \texttt{11275209713027}\\
66 & \texttt{-1570953846777857125552} & 114 & \texttt{-7594646101115}\\
67 & \texttt{1048646661502428270101} & 115 & \texttt{5116103222979}\\
68 & \texttt{-700218980255149337419} & 116 & \texttt{-3446823650776}\\
69 & \texttt{467706658769574787794} & 117 & \texttt{2322448141062}\\
70 & \texttt{-312495952372514605220} & 118 & \texttt{-1565018183286}\\
71 & \texttt{208853983248893978479} & 119 & \texttt{1054722907119}\\
72 & \texttt{-139625632876836795082} & 120 & \texttt{-710889734027}\\
73 & \texttt{93370184780010521692} & 121 & \texttt{479192756556}\\
74 & \texttt{-62455218655122854307} & 122 & \texttt{-323043990703}\\
75 & \texttt{41787232188848573399} & 123 & \texttt{217798963240}\\
76 & \texttt{-27965968564889325681} & 124 & \texttt{-146856098205}\\
77 & \texttt{18720810702278409496} & 125 & \texttt{99030627498}\\
78 & \texttt{-12535025364383383829} & 126 & \texttt{-66786362945}\\
79 & \texttt{8395158782378221580} & 127 & \texttt{45044952785}\\
\bottomrule\end{tabular}\end{center}

\end{document}